\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Symmetric Groups: Transposition Generation, the Sign Homomorphism, Alternating Groups, and Cycle-Type Conjugacy in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{SymmetricGroup.lean}, namespace \texttt{SymmetricGroups}) establishing the foundational structure theory of finite symmetric groups $S_n$ and alternating groups $A_n$ over $\mathrm{Fin}\,n$. Representing permutations explicitly as bijections with two-sided inverses, we machine-check: (i) the group axioms on $S_n$ and its exact order $|S_n| = n!$ via a constructive duplicate-free enumeration \texttt{allPerms}; (ii) transpositions, adjacent transpositions, disjoint swap commutation, and the conjugation formula $\pi (i\,j) \pi^{-1} = (\pi(i)\,\pi(j))$; (iii) explicit factorization of every transposition into an odd number of adjacent transpositions and generation of $S_n$ by both transpositions and adjacent transpositions; (iv) the inversion-count definition of the sign map $\mathrm{sgn} : S_n \to \{+1,-1\}$, its multiplicativity, the evaluation $\mathrm{sgn}((i\,j)) = -1$, and well-definedness of permutation parity under arbitrary transposition factorizations; (v) the alternating subgroup $A_n = \ker(\mathrm{sgn})$ as a normal subgroup of $S_n$, its exact index $2$ for $n \ge 2$ ($2|A_n| = n!$), and generation of $A_n$ by $3$-cycles; and (vi) list-encoded cycles, commutation of disjoint cycles, conjugation invariance of cycle type, and conjugacy of full disjoint cycle decompositions sharing the same cycle type. All 36 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with 18 core results avoiding choice altogether).
\end{abstract}


\section{Introduction}
The finite symmetric group $S_n$ and its index-$2$ alternating subgroup $A_n$ occupy a central role in algebra and combinatorics \cite{dummit2004,rotman1995,sagan2001}. A classic difficulty in introductory and formal treatments alike is proving rigorously that permutation parity is well-defined: every permutation admits infinitely many factorizations into transpositions, yet the length modulo $2$ of every such factorization is an invariant determined by the inversion count. Equally fundamental are the canonical generating sets of $S_n$ (transpositions and adjacent transpositions) and $A_n$ ($3$-cycles), as well as the combinatorial description of conjugacy in $S_n$ via cycle types.

This paper accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{SymmetricGroup.lean}, namespace \texttt{SymmetricGroups}). Every definition, lemma, and theorem is verified directly by the Lean~4.37.1 kernel without Mathlib, \texttt{sorry}, \texttt{native\_decide}, or custom axioms. The complete verification log and \texttt{\#print axioms} audit of 36 declarations are archived in \texttt{anc/verification.log}.

\section{The Symmetric Group and Its Exact Order}

We define the factorial function recursively (\texttt{fact}) and construct the duplicate-free exhaustive enumeration \texttt{allFin n : List (Fin n)} of length $n$ (\texttt{length\_allFin}, \texttt{mem\_allFin}, \texttt{nodup\_allFin}), together with a constructive decision procedure \texttt{forall\_fin\_dec} for universal quantification over $\mathrm{Fin}\,n$.

\begin{definition}[Permutations and Group Operations]
A permutation $\pi \in S_n$ (\texttt{Perm n}) is a structure consisting of functions \texttt{toFun}, \texttt{invFun} $: \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ equipped with proofs \texttt{left\_inv} and \texttt{right\_inv} that they are two-sided inverses. We coerce $\pi$ to its forward function and prove extensionality (\texttt{Perm.ext}): two permutations agree iff their forward functions agree pointwise (since inverses are unique).
\begin{itemize}
\item The identity $1$ is $\mathrm{id}$, multiplication is composition $(\pi \sigma)(x) = \pi(\sigma(x))$, and inversion swaps \texttt{toFun} and \texttt{invFun}.
\item Conjugation is defined by $\mathrm{conj}(\pi,\sigma) = \pi \sigma \pi^{-1}$, and \texttt{mulList} multiplies a finite list of permutations from left to right via right fold.
\end{itemize}
\end{definition}

All group axioms (\texttt{mul\_assoc}, \texttt{one\_mul}, \texttt{mul\_one}, \texttt{inv\_mul\_cancel}, \texttt{mul\_inv\_cancel}), basic consequences (\texttt{inv\_inv}, \texttt{mul\_inv\_rev}, cancellation laws \texttt{mul\_left\_cancel} and \texttt{mul\_right\_cancel}), and decidable equality (\texttt{DecidableEq (Perm n)}) are proved directly. Moreover, conjugation is a group homomorphism distributing over list products (\texttt{conj\_mul}, \texttt{conj\_mulList}).

\begin{definition}[Transpositions and Adjacent Transpositions]
For $i, j \in \mathrm{Fin}\,n$, the transposition \texttt{swap i j} exchanges $i$ and $j$ and fixes all other elements (reducing to $1$ when $i = j$). A permutation $\sigma$ satisfies \texttt{IsTransposition} if $\sigma = \mathrm{swap}\,i\,j$ for some $i \ne j$. For $k \in \mathbb{N}$ with $k + 1 < n$, the adjacent transposition \texttt{adjSwap k h} swaps $k$ and $k + 1$, defining the predicate \texttt{IsAdjTransposition}.
\end{definition}

The formalization establishes the fundamental identities: \texttt{swap\_self}, \texttt{swap\_comm}, \texttt{swap\_mul\_self}, \texttt{swap\_inv}, commutation of disjoint transpositions (\texttt{swap\_comm\_disjoint}), and the conjugation formula:
\begin{lemma}[Conjugation of Transpositions]
For every $\pi \in S_n$ and all $i, j \in \mathrm{Fin}\,n$,
\[
\pi \cdot \mathrm{swap}(i, j) \cdot \pi^{-1} = \mathrm{swap}(\pi(i), \pi(j)) \qquad (\texttt{conj\_swap}).
\]
\end{lemma}
\begin{proof}
We check equality pointwise at $x \in \mathrm{Fin}\,n$ by splitting on $x = \pi(i)$, $x = \pi(j)$, and $x \notin \{\pi(i), \pi(j)\}$, using \texttt{left\_inv} and \texttt{right\_inv} (in particular, $\pi^{-1}(x) \notin \{i, j\}$ in the third case).
\end{proof}

To enumerate $S_n$ and prove its exact order, we define the embedding \texttt{liftPerm : Perm n -> Perm (n + 1)} fixing $\mathrm{last}\,n$ and the restriction \texttt{restrictLast} of any permutation fixing $\mathrm{last}\,n$.

\begin{theorem}[Decomposition and Exact Order $|S_n| = n!$]
\leavevmode
\begin{enumerate}
\item Every $\pi \in S_{n+1}$ factors as $\pi = \mathrm{swap}(k, \mathrm{last}\,n) \cdot \mathrm{liftPerm}(\sigma)$ for $k = \pi(\mathrm{last}\,n)$ and some $\sigma \in S_n$ (\texttt{perm\_decomp\_last}).
\item Defining \texttt{allPerms 0 := [1]} and \texttt{allPerms (n + 1)} as the flat map over $k \in \mathrm{allFin}(n+1)$ and $\sigma \in \mathrm{allPerms}\,n$ of $\mathrm{swap}(k, \mathrm{last}\,n) \cdot \mathrm{liftPerm}(\sigma)$, the list \texttt{allPerms n} is duplicate-free, contains every $\pi \in S_n$, and satisfies $|\mathrm{allPerms}\,n| = n!$ (\texttt{perm\_card}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), $\tau = \mathrm{swap}(\pi(\mathrm{last}\,n), \mathrm{last}\,n) \cdot \pi$ fixes $\mathrm{last}\,n$, so $\tau = \mathrm{liftPerm}(\mathrm{restrictLast}\,\tau)$ and multiplying on the left by the involution $\mathrm{swap}(\pi(\mathrm{last}\,n), \mathrm{last}\,n)$ recovers $\pi$. For (2), length and membership follow by induction on $n$. Duplicate-freeness uses \texttt{nodup\_flatMap\_disjoint}: within a fixed $k$, injectivity follows from left cancellation and \texttt{liftPerm\_injective}; across distinct $k_1 \ne k_2$, evaluating at $\mathrm{last}\,n$ recovers $k_1 = k_2$, a contradiction.
\end{proof}

\section{Generation by Transpositions and Adjacent Transpositions}

\begin{lemma}[Adjacent Factorization of Transpositions]
For all $i \ne j$ in $\mathrm{Fin}\,n$, there exists a list $L$ of adjacent transpositions such that $\mathrm{mulList}(L) = \mathrm{swap}(i, j)$ and $|L| \equiv 1 \pmod 2$ (\texttt{swap\_eq\_prod\_adjSwaps\_odd}).
\end{lemma}
\begin{proof}
By symmetry (\texttt{swap\_comm}), assume $i < j$ and write $j = i + d + 1$. We construct \texttt{swapToAdjAux i d h} inductively on $d$: for $d = 0$, the singleton list $[\mathrm{adjSwap}\,i]$ has length $1$; for $d + 1$, let $\tau = \mathrm{adjSwap}(i + d + 1)$ and wrap the inner list $L'$ as $\tau :: (L' \mathbin{+\!+} [\tau])$. By \texttt{conj\_swap} and $\tau = \tau^{-1}$, this product equals $\tau \cdot \mathrm{swap}(i, i + d + 1) \cdot \tau^{-1} = \mathrm{swap}(i, i + d + 2)$, and its length is $2d + 3$, which is odd.
\end{proof}

\begin{theorem}[Transposition and Adjacent Generation]
Every $\pi \in S_n$ is a finite product of non-trivial transpositions (\texttt{perm\_eq\_prod\_swaps}) and also a finite product of adjacent transpositions (\texttt{perm\_eq\_prod\_adjSwaps}).
\end{theorem}
\begin{proof}
For \texttt{perm\_eq\_prod\_swaps}, we induct on $n$: the case $n = 0$ is immediate from the empty product. For $n + 1$, apply \texttt{perm\_decomp\_last} to write $\pi = \mathrm{swap}(j, \mathrm{last}\,n) \cdot \mathrm{liftPerm}(\sigma)$. By the induction hypothesis, $\sigma = \mathrm{mulList}(L)$ for a list of transpositions; since \texttt{liftPerm} commutes with \texttt{mulList} and maps $\mathrm{swap}(a, b)$ to $\mathrm{swap}(a.\mathrm{castSucc}, b.\mathrm{castSucc})$, we prepend $\mathrm{swap}(j, \mathrm{last}\,n)$ (or omit it if $j = \mathrm{last}\,n$). Replacing each transposition in the resulting list via \texttt{swap\_eq\_prod\_adjSwaps\_odd} yields \texttt{perm\_eq\_prod\_adjSwaps}.
\end{proof}

\section{Inversion Count, the Sign Homomorphism, and Parity}

To define the sign without assuming parity well-definedness a priori, we use the inversion count \cite{sagan2001}. Define the recursive finite sum \texttt{finSum} over $\mathrm{Fin}\,m$, the inversion indicator
\[
\mathrm{invPair}(\pi, i, j) = \begin{cases} 1 & \text{if } i < j \text{ and } \pi(j) < \pi(i), \\ 0 & \text{otherwise}, \end{cases}
\]
the row count $\mathrm{rowInv}(\pi, i) = \sum_j \mathrm{invPair}(\pi, i, j)$, and the total inversion count $\mathrm{inversions}(\pi) = \sum_i \mathrm{rowInv}(\pi, i)$. Clearly $\mathrm{inversions}(1) = 0$ (\texttt{inversions\_one}).

\begin{lemma}[Adjacent-Swap Inversion Balance]
Let $k + 1 < n$ and $\tau = \mathrm{adjSwap}\,k$. For every $\pi \in S_n$,
\[
\mathrm{inversions}(\pi \tau) + \mathrm{invPair}(\pi, k, k+1)
= \mathrm{inversions}(\pi) + \mathrm{invPair}(\pi \tau, k, k+1)
\qquad (\texttt{inversions\_mul\_adjSwap\_eq}).
\]
\end{lemma}
\begin{proof}
We establish two auxiliary sum lemmas: \texttt{finSum\_pair\_eq} tracks the change in \texttt{finSum} when two functions agree outside $\{k, k+1\}$, and \texttt{finSum\_swap\_adj} deduces invariance under precomposition with $\tau$. For any row $i \notin \{k, k+1\}$, $\tau(i) = i$ and comparing $i < j$ against $i < \tau(j)$ matches for every $j$, so $\mathrm{rowInv}(\pi\tau, i) = \mathrm{rowInv}(\pi, i)$ by \texttt{finSum\_swap\_adj}. For the pair of rows $\{k, k+1\}$, the combined contribution of every column $j \notin \{k, k+1\}$ is unchanged (zero when $j < k$, swapped between rows $k$ and $k+1$ when $j > k+1$), while inside $\{k, k+1\}^2$ the only possibly nonzero term is $(k, k+1)$. Applying \texttt{finSum\_pair\_eq} finishes the proof.
\end{proof}

Define the sign of $\pi \in S_n$ by
\[
\mathrm{sign}(\pi) := \begin{cases} 1 & \text{if } \mathrm{inversions}(\pi) \equiv 0 \pmod 2, \\ -1 & \text{otherwise}, \end{cases}
\]
which equals $(-1)^{\mathrm{inversions}(\pi)}$ (\texttt{sign\_eq\_neg\_one\_pow}).

\begin{theorem}[Sign Homomorphism and Well-Definedness of Parity]
\leavevmode
\begin{enumerate}
\item $\mathrm{sign}(1) = 1$ (\texttt{sign\_one}), $\mathrm{sign}(\pi \cdot \mathrm{adjSwap}\,k) = -\mathrm{sign}(\pi)$ (\texttt{sign\_mul\_adjSwap}), and $\mathrm{sign}(\mathrm{adjSwap}\,k) = -1$ (\texttt{sign\_adjSwap}).
\item $\mathrm{sign}(\pi \sigma) = \mathrm{sign}(\pi)\,\mathrm{sign}(\sigma)$ for all $\pi, \sigma \in S_n$ (\texttt{sign\_mul}). Consequently, $\mathrm{sign}(\pi^{-1}) = \mathrm{sign}(\pi)$ (\texttt{sign\_inv}) and $\mathrm{sign}(\pi \sigma \pi^{-1}) = \mathrm{sign}(\sigma)$ (\texttt{sign\_conj}).
\item For every non-trivial transposition $\mathrm{swap}(i, j)$ with $i \ne j$, $\mathrm{sign}(\mathrm{swap}(i, j)) = -1$ (\texttt{sign\_swap}).
\item If $L$ is any list of non-trivial transpositions, then $\mathrm{sign}(\mathrm{mulList}\,L) = (-1)^{|L|}$ (\texttt{sign\_prod\_swaps}). Hence if two lists $L_1, L_2$ of transpositions satisfy $\mathrm{mulList}\,L_1 = \mathrm{mulList}\,L_2$, then $|L_1| \equiv |L_2| \pmod 2$ (\texttt{parity\_well\_defined}).
\end{enumerate}
\end{theorem}
\begin{proof}
In (1), injectivity of $\pi$ forces $\pi(k) \ne \pi(k+1)$, so by \texttt{inversions\_mul\_adjSwap\_eq} the inversion count changes by exactly $\pm 1$, flipping the sign. For (2), factor $\sigma$ into adjacent transpositions using \texttt{perm\_eq\_prod\_adjSwaps} and induct on the list length (\texttt{sign\_mul\_of\_adjList}). For (3), factor $\mathrm{swap}(i, j)$ into an odd list of adjacent transpositions via \texttt{swap\_eq\_prod\_adjSwaps\_odd} and evaluate $(-1)^{|L|} = -1$. Statement (4) follows immediately by induction using (2) and (3).
\end{proof}

\section{The Alternating Group $A_n$ and 3-Cycle Generation}

We define \texttt{IsEven} ($\mathrm{sign}\,\pi = 1$), \texttt{IsOdd} ($\mathrm{sign}\,\pi = -1$), the lightweight structures \texttt{Subgroup n} and \texttt{Subgroup.IsNormal}, the alternating subgroup \texttt{AltSubgroup n}, and the subtype \texttt{AltGroup n := \{ pi : Perm n // sign pi = 1 \}} equipped with inherited group operations.

\begin{theorem}[Normality and Index 2]
\leavevmode
\begin{enumerate}
\item $A_n$ is a normal subgroup of $S_n$ (\texttt{alt\_isNormal}).
\item Letting \texttt{evenPerms n} and \texttt{oddPerms n} filter \texttt{allPerms n} by $\mathrm{sign} = 1$ and $\mathrm{sign} = -1$ respectively, both lists are duplicate-free, partition \texttt{allPerms n}, and for every $n \ge 2$ satisfy
\[
2 \cdot |\mathrm{evenPerms}\,n| = n! \qquad (\texttt{alt\_card\_mul\_two}).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
Normality follows directly from \texttt{sign\_conj}. For $n \ge 2$, fix the odd involution $t = \mathrm{adjSwap}\,0$. Left multiplication $\pi \mapsto t\pi$ is injective (by \texttt{mul\_left\_cancel}), maps \texttt{evenPerms n} into \texttt{oddPerms n}, and maps \texttt{oddPerms n} into \texttt{evenPerms n} (since $\mathrm{sign}(t\pi) = -\mathrm{sign}(\pi)$). By the duplicate-free subset bound \texttt{length\_le\_of\_nodup\_subset}, both filtered lists have equal length; combining with $|\mathrm{evenPerms}\,n| + |\mathrm{oddPerms}\,n| = n!$ (\texttt{evenPerms\_add\_oddPerms}) yields $2|\mathrm{evenPerms}\,n| = n!$.
\end{proof}

Define the $3$-cycle $\mathrm{cycle3}(a, b, c) := \mathrm{swap}(a, b) \cdot \mathrm{swap}(b, c)$ and the predicate \texttt{IsThreeCycle} requiring $a, b, c$ pairwise distinct. We verify the cycle action (\texttt{cycle3\_apply\_a/b/c/other}), evenness (\texttt{cycle3\_isEven}), inverse $\mathrm{cycle3}(a, b, c)^{-1} = \mathrm{cycle3}(a, c, b)$ (\texttt{cycle3\_inv}), order $3$ (\texttt{cycle3\_order\_three}), and conjugation $\pi\,\mathrm{cycle3}(a,b,c)\,\pi^{-1} = \mathrm{cycle3}(\pi(a),\pi(b),\pi(c))$ (\texttt{conj\_cycle3}).

\begin{theorem}[3-Cycle Generation of $A_n$]
Every even permutation $\pi \in A_n$ is a finite product of non-trivial $3$-cycles (\texttt{alt\_generated\_by\_3cycles}).
\end{theorem}
\begin{proof}
First, \texttt{swap\_mul\_swap\_eq\_3cycles} shows that any product $\mathrm{swap}(a, b) \cdot \mathrm{swap}(c, d)$ ($a \ne b$, $c \ne d$) is a product of $0$, $1$, or $2$ three-cycles: if $\{a, b\} = \{c, d\}$ it equals $1$; if the pairs share one element, rewriting via \texttt{swap\_comm} produces a single $3$-cycle; if all four elements are distinct, inserting $\mathrm{swap}(b, c)^2 = 1$ yields $\mathrm{cycle3}(a, b, c) \cdot \mathrm{cycle3}(b, c, d)$. Given $\pi \in A_n$, factor $\pi = \mathrm{mulList}(S)$ into transpositions; by \texttt{sign\_prod\_swaps}, $|S|$ is even. Pairing adjacent elements of $S$ inductively (\texttt{swapList\_even\_eq\_3cycles}) expresses $\pi$ as a product of $3$-cycles.
\end{proof}

(Note that for $n < 3$, the unique even permutation is $1$, represented by the empty product.)

\section{Cycles, Disjoint Commutation, and Cycle-Type Conjugacy}

For any list $l : \mathrm{List}(\mathrm{Fin}\,n)$, define \texttt{cycleOfList l} recursively by sending $[] \mapsto 1$, $[a] \mapsto 1$, and $a :: b :: r \mapsto \mathrm{swap}(a, b) \cdot \mathrm{cycleOfList}(b :: r)$.

\begin{proposition}[Cycle Properties]
\leavevmode
\begin{enumerate}
\item $\pi \cdot \mathrm{cycleOfList}(l) \cdot \pi^{-1} = \mathrm{cycleOfList}(l.\mathrm{map}\,\pi)$ (\texttt{conj\_cycleOfList}).
\item If $x \notin l$, then $\mathrm{cycleOfList}(l)(x) = x$ (\texttt{cycleOfList\_apply\_of\_not\_mem}).
\item If $l_1$ and $l_2$ are disjoint, then $\mathrm{cycleOfList}(l_1)$ and $\mathrm{cycleOfList}(l_2)$ commute (\texttt{cycleOfList\_comm\_of\_disjoint}).
\item If $l$ is duplicate-free, then $\mathrm{sign}(\mathrm{cycleOfList}(l)) = (-1)^{|l| - 1}$ (\texttt{sign\_cycleOfList}).
\end{enumerate}
\end{proposition}
\begin{proof}
All four statements follow by structural induction on lists using \texttt{conj\_swap}, \texttt{swap\_apply\_of\_ne}, \texttt{swap\_comm\_disjoint}, \texttt{sign\_mul}, and \texttt{sign\_swap}.
\end{proof}

For a list of cycles $cs : \mathrm{List}(\mathrm{List}(\mathrm{Fin}\,n))$, define $\mathrm{permOfCycles}(cs) := \mathrm{mulList}(cs.\mathrm{map}\,\mathrm{cycleOfList})$ and its cycle type $\mathrm{cycleType}(cs) := cs.\mathrm{map}\,\mathrm{List.length}$. Conjugation preserves cycle type: $\pi\,\mathrm{permOfCycles}(cs)\,\pi^{-1} = \mathrm{permOfCycles}(cs.\mathrm{map}\,(\mathrm{List.map}\,\pi))$ (\texttt{conj\_permOfCycles}) and $\mathrm{cycleType}(cs.\mathrm{map}\,(\mathrm{List.map}\,\pi)) = \mathrm{cycleType}(cs)$ (\texttt{cycleType\_conj}).

\begin{theorem}[Cycle-Type Conjugacy]
Let $cs_1, cs_2$ be lists of cycles whose flattenings $cs_1.\mathrm{flatten}$ and $cs_2.\mathrm{flatten}$ are both duplicate-free and contain every element of $\mathrm{Fin}\,n$ (with fixed points represented as length-$1$ cycles). If $\mathrm{cycleType}(cs_1) = \mathrm{cycleType}(cs_2)$, then there exists $\pi \in S_n$ such that
\[
\pi \cdot \mathrm{permOfCycles}(cs_1) \cdot \pi^{-1} = \mathrm{permOfCycles}(cs_2)
\qquad (\texttt{conj\_of\_same\_cycleType}).
\]
\end{theorem}
\begin{proof}
Equal cycle types imply equal flattened lengths. Using recursive positional lookup (\texttt{listLookup}), we construct the explicit permutation $\pi$ (\texttt{permFromLists}) mapping $cs_1.\mathrm{flatten}$ elementwise onto $cs_2.\mathrm{flatten}$; duplicate-freeness and full coverage verify \texttt{left\_inv} and \texttt{right\_inv} (\texttt{listLookup\_left\_inv}). Since $\mathrm{cycleType}(cs_1) = \mathrm{cycleType}(cs_2)$, splitting the flattened equality along cycle boundaries (\texttt{map\_cycles\_eq\_of\_flatten}) gives $cs_1.\mathrm{map}\,(\mathrm{List.map}\,\pi) = cs_2$, and \texttt{conj\_permOfCycles} concludes the proof.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{SymmetricGroup.lean} (1{,}667 lines, 68{,}296 bytes) were checked by Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, and zero custom axioms. Table~\ref{tab:axioms} summarizes a representative subset of the 36 \texttt{\#print axioms} checks archived verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Permutation extensionality & \texttt{Perm.ext} & \texttt{Quot.sound} \\
Associativity in $S_n$ & \texttt{mul\_assoc} & \texttt{propext, Quot.sound} \\
Right inverse in $S_n$ & \texttt{mul\_inv\_cancel} & \texttt{propext, Quot.sound} \\
Exact order $|S_n| = n!$ & \texttt{perm\_card} & \texttt{propext, Quot.sound} \\
Disjoint swaps commute & \texttt{swap\_comm\_disjoint} & \texttt{propext, Quot.sound} \\
Conjugation of swaps & \texttt{conj\_swap} & \texttt{propext, Quot.sound} \\
Odd adj.\ swap factorization & \texttt{swap\_eq\_prod\_adjSwaps\_odd} & \texttt{propext, Classical.choice, Quot.sound} \\
Transposition generation & \texttt{perm\_eq\_prod\_swaps} & \texttt{propext, Quot.sound} \\
Adjacent generation & \texttt{perm\_eq\_prod\_adjSwaps} & \texttt{propext, Classical.choice, Quot.sound} \\
Inversion balance equation & \texttt{inversions\_mul\_adjSwap\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Sign of transposition & \texttt{sign\_swap} & \texttt{propext, Classical.choice, Quot.sound} \\
Sign multiplicativity & \texttt{sign\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
Sign of transposition product & \texttt{sign\_prod\_swaps} & \texttt{propext, Classical.choice, Quot.sound} \\
Parity well-definedness & \texttt{parity\_well\_defined} & \texttt{propext, Classical.choice, Quot.sound} \\
Normality of $A_n$ & \texttt{alt\_isNormal} & \texttt{propext, Classical.choice, Quot.sound} \\
Index 2 ($2|A_n| = n!$) & \texttt{alt\_card\_mul\_two} & \texttt{propext, Classical.choice, Quot.sound} \\
3-cycle order 3 & \texttt{cycle3\_order\_three} & \texttt{propext, Quot.sound} \\
Swap pair to 3-cycles & \texttt{swap\_mul\_swap\_eq\_3cycles} & \texttt{propext, Quot.sound} \\
3-cycle generation of $A_n$ & \texttt{alt\_generated\_by\_3cycles} & \texttt{propext, Classical.choice, Quot.sound} \\
Disjoint cycles commute & \texttt{cycleOfList\_comm\_of\_disjoint} & \texttt{propext, Quot.sound} \\
Sign of a $k$-cycle & \texttt{sign\_cycleOfList} & \texttt{propext, Classical.choice, Quot.sound} \\
Cycle-type invariance & \texttt{cycleType\_conj} & \texttt{propext, Quot.sound} \\
Cycle-type conjugacy & \texttt{conj\_of\_same\_cycleType} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Selected entries from the Lean~4.37.1 kernel axiom audit of \texttt{SymmetricGroup.lean} (namespace \texttt{SymmetricGroups}; full 36-declaration log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).


\begin{thebibliography}{9}
\bibitem{dummit2004}
D.~S. Dummit and R.~M. Foote, \emph{Abstract Algebra}, 3rd ed., John Wiley \& Sons, 2004.
\bibitem{rotman1995}
J.~J. Rotman, \emph{An Introduction to the Theory of Groups}, 4th ed., Graduate Texts in Mathematics, vol.~148, Springer, 1995.
\bibitem{sagan2001}
B.~E. Sagan, \emph{The Symmetric Group: Representations, Combinatorial Algorithms, and Symmetric Functions}, 2nd ed., Graduate Texts in Mathematics, vol.~203, Springer, 2001.
\bibitem{moura2021}
L. de Moura and S. Ullrich, ``The Lean 4 Theorem Prover and Programming Language,'' in \emph{CADE 28}, LNCS 12699, Springer, 2021, pp.~625--635.
\end{thebibliography}
\end{document}